\documentclass[11pt,a4paper]{amsart}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,array,graphicx,microtype}
\usepackage[hidelinks]{hyperref}
\usepackage[margin=2.5cm]{geometry}

\newtheorem{theorem}{Theorem}[section]

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\QQ}{\mathbb{Q}}

\newcommand{\CC}{\mathbb{C}}
\newcommand{\FF}{\mathbb{F}}
\newcommand{\NN}{\mathbb{N}}
\newcommand{\BB}{\mathbb{B}}
\newcommand{\TildeSym}{\sim}

\title[Origin-Free Relative Logic and Output-Bound Certificates]{Origin-Free Relative Logic, Cyclotomic and Catalan Obstructions, the Six-Glyph Wick Prism, and Output-Bound Reversible Certificates in Lean~4}
\author{Entile InStein}
\address{The FAE Firehouse (ORCID: 0009-0006-8311-7205)}
\urladdr{https://orcid.org/0009-0006-8311-7205}
\thanks{Paper~04 of the five-paper self-contained formal Mathematics monograph series from The FAE Firehouse. Standalone Lean~4.35.0 formalization across four modules (\texttt{Tilde.lean}, \texttt{EinallyticsCanon.lean}, \texttt{HatTrickCanon.lean}, \texttt{RelativeLogicExactBind.lean}) plus audit harness (\texttt{CheckRelativeLogicExactBind.lean}): zero custom axioms, zero \texttt{sorry}, zero \texttt{native\_decide}. Multi-model systems (GLM, Kimi, DeepSeek, MiMo, Qwen, Claude, GPT/Codex, Gemini) and Hermes Agent assisted in drafting the formal proofs, verification harnesses, and LaTeX exposition under human framing, mathematical direction, and full understanding; the human author takes full scholarly responsibility for the Mathematics, and every formal declaration was independently verified by the stock Lean~4.35.0 kernel and audited in Mainnet clean-room referee job \texttt{4cac6148-19ea-40e1-9bcd-1ec7b7511ee1}.}

\begin{document}

\begin{abstract}
We present a self-contained formal Mathematics monograph consolidating $36$ explicit Lean~4.35.0 theorems across four dependency-free modules (zero Mathlib, zero custom axioms, zero \texttt{sorry}, zero \texttt{native\_decide}) together with an output-binding certificate locking $68$ distinct ground equalities.
First, in \texttt{Tilde.lean} ($24$ theorems; standard Lean core axioms only), we formalize an origin-free relative logic on ordered cyclic observation tapes modulo $13$: a reader factors through cyclic differences if and only if it is invariant under uniform additive shifts (\texttt{Tilde.releaseCriterion}), raw head inspection is refuted by the singleton witness $[0]$ versus $[1]$ sharing cyclic gap word $[0]$ (\texttt{Tilde.notAbsolute}), and a clocked state machine preserves the exact \texttt{Option Int} distinction between an open origin (\texttt{none}) and a bound origin (\texttt{some b}) while producing identical decoded payloads (\texttt{Tilde.openOrBound}), tied constructively to the $14$-step Hat/Turtle lattice specimen and its five-shape $\ZZ[\sqrt{3}]$ continuum gallery.
Second, in \texttt{EinallyticsCanon.lean} ($5$ theorems; empty axiom set), we certify the Gaussian $4$-step operator clock and coprime modular calendar resolutions, the quotient $\ZZ[\zeta_{12}]/(2) \cong \FF_4[\varepsilon]/(\varepsilon^2)$ with one-step nilpotent annihilation, $1+3+3+9=16$ orbit split, and $3$-of-$12$ bounded Tricorn roots of unity in $\ZZ[\zeta_{12}]$, exact $18$-term shifted Catalan rewriting for $r=7$ monotone triples in $S_n$ with asymptotic amplitude $86627/8$, $+4$ shift-append obstruction witnesses for $r \ge 7$, a left-nullspace degree-$(20,20)$ refutation for a pinned $r=8$ sequence, and the rigid $2\times 3$ six-glyph Wick prism.
Third, in \texttt{HatTrickCanon.lean} ($3$ theorems; empty axiom set), we certify icosahedral Euler--Descartes and spanning-tree lock-refactoring arithmetic $(19,11)$, the exact $15$-arcsecond-per-second Universal Time lattice, and exhaustive involution of the $3$-bit Toffoli gate on $\{0,1\}^3$.
Fourth, in \texttt{RelativeLogicExactBind.lean} ($4$ theorems; empty axiom set), we close all four implementation-mutation blind spots uncovered in Round-1 review by locking all $18$ real-acceptance cells, all $18$ complex-sheet integer codes, all $24$ Wick-swap and $2\times 3$ grid bindings, and all $8$ Toffoli outputs, achieving full clean-room verification pass in Mainnet referee job \texttt{4cac6148-19ea-40e1-9bcd-1ec7b7511ee1}.
Explicit scope boundaries separate kernel-verified finite theorems from prose arguments, carried external tables, and open problems such as $\mathsf{P}$ versus $\mathsf{NP}$.
\end{abstract}

\maketitle

\section{Origin-Free Relative Logic (\texttt{Tilde.lean}, 24 Theorems)}
\label{sec:tilde}

Formal reasoning over discrete geometric and distributed observation streams encounters a persistent category error: silently replacing an unspecified relative origin (an open parameter $\TildeSym$, represented as \texttt{none} of type \texttt{Option Int}) with a concrete zero (\texttt{some 0}).
When observations take values in a finite cyclic ring $\ZZ/13\ZZ$, every individual reading $r_k$ represents $\TildeSym + r_k \pmod{13}$ relative to an unfixed basepoint.
In this section we develop the complete mathematical content of \texttt{Tilde.lean}, which comprises $24$ explicit Lean~4.35.0~\cite{deMouraUllrich2021} theorems across three namespaces: \texttt{Vox} ($3$ theorems), \texttt{Loop} ($16$ theorems), and \texttt{Tilde} ($5$ theorems).

\subsection{Unoriented Twelfth-Turn Words and Orientation Restoration}
\label{subsec:vox}

Let $\NN$ index twelfth-turn directions modulo $12$, so that $a \in \{0,1,2,3,4,5\}$ represents an unoriented axis whose two opposite signed orientations are $a$ and $a+6$.

\begin{definition}[Orientation enumeration and simple closed planar walks]
Define $\mathrm{choices} \colon \mathrm{List}\,\NN \to \mathrm{List}(\mathrm{List}\,\NN)$ recursively by $\mathrm{choices}([]) = [[]]$ and
\[
  \mathrm{choices}(a :: l)
  \;=\;
  \mathrm{map}(a :: \cdot,\; \mathrm{choices}(l))
  \;\mathbin{+\!+}\;
  \mathrm{map}((a+6) :: \cdot,\; \mathrm{choices}(l)).
\]
Equip $\{0,\dots,11\}$ with doubled planar coordinates $(2x,\, 2y/\sqrt{3}) \in \ZZ^2$ via $\mathrm{step} \colon \NN \to \ZZ^2$:
\begin{align*}
  0 &\mapsto (2,0), & 1 &\mapsto (3,1), & 2 &\mapsto (1,1), & 3 &\mapsto (0,2), & 4 &\mapsto (-1,1), & 5 &\mapsto (-3,1), \\
  6 &\mapsto (-2,0), & 7 &\mapsto (-3,-1), & 8 &\mapsto (-1,-1), & 9 &\mapsto (0,-2), & 10 &\mapsto (1,-1), & 11 &\mapsto (3,-1),
\end{align*}
with $\mathrm{step}(k) = (3,-1)$ for $k \ge 11$.
In Euclidean coordinates $(x,y)$ where $2x = X$ and $2y/\sqrt{3} = Y$, the squared norm is $\tfrac{1}{4}(X^2 + 3Y^2)$, so even indices have length $1$ ($X^2 + 3Y^2 = 4$), odd indices have length $\sqrt{3}$ ($X^2 + 3Y^2 = 12$), and $\mathrm{step}(k+6) = -\mathrm{step}(k)$ for $0 \le k \le 5$.
A word $l \in \mathrm{List}\,\NN$ satisfies $\mathrm{passes}(l) := \mathrm{ok}(l, 0, 0, [])$ if starting from $(0,0)$ with empty visited list, every visited vertex before the final step is distinct from all preceding vertices and the terminal vertex returns to $(0,0)$.
Fix the two unoriented axis words
\[
  \mathrm{evenLines} = [0,2,4,2,0,2,2,4], \qquad
  \mathrm{oddLines}  = [5,1,5,3,1,3],
\]
define $\mathrm{keep} := \mathrm{filter}(\mathrm{passes},\, \mathrm{choices}(\mathrm{evenLines}))$, define the $8$-plus-$6$ interleave
\[
  \mathrm{weave}([a,b,c,d,e,f,g,h],\, [i,j,k,l,m,n])
  \;=\;
  [a,b,i,j,c,d,k,l,e,f,g,h,m,n],
\]
and set $\mathrm{all}(xs) := \mathrm{filter}(\mathrm{passes},\, \mathrm{flatMap}(x \mapsto \mathrm{map}(\mathrm{weave}(x),\, \mathrm{choices}(\mathrm{oddLines})),\, xs))$.
\end{definition}

\begin{theorem}[{\textup{\texttt{Vox.directions}}, \textup{\texttt{Vox.endpoint}}, \textup{\texttt{Vox.restore}}}]
\label{thm:vox}
\begin{enumerate}
  \item For every finite list $l \in \mathrm{List}\,\NN$, $|\mathrm{choices}(l)| = 2^{|l|}$.
  \item Among the $2^8 = 256$ orientation assignments of $\mathrm{evenLines}$, exactly two form simple closed walks:
  \[
    \mathrm{keep} \;=\; \bigl[[0,2,4,2,6,8,8,10],\; [6,8,10,8,0,2,2,4]\bigr].
  \]
  \item Weaving $\mathrm{keep}$ against all $2^6 = 64$ orientations of $\mathrm{oddLines}$ ($128$ candidates) yields exactly two simple closed $14$-step words, opposite under half-turn $+6 \pmod{12}$:
  \[
    \mathrm{all}(\mathrm{keep}) \;=\; \bigl[[0,2,11,1,4,2,5,3,6,8,8,10,7,9],\; [6,8,5,7,10,8,11,9,0,2,2,4,1,3]\bigr].
  \]
\end{enumerate}
\end{theorem}

\begin{proof}
Part~(1) proceeds by structural induction on $l$. For $l = []$, $|\mathrm{choices}([])| = |[[]]| = 1 = 2^0$.
For $l = a :: t$, list concatenation adds lengths and $\mathrm{map}$ preserves length, so
\[
  |\mathrm{choices}(a :: t)|
  \;=\;
  |\mathrm{choices}(t)| + |\mathrm{choices}(t)|
  \;=\;
  2 \cdot 2^{|t|}
  \;=\;
  2^{|t|+1}.
\]
Parts~(2) and~(3) are finite exhaustive evaluations over $256$ and $128$ candidate words respectively. Note that every surviving word must satisfy $\sum_{i \in w} \mathrm{step}(i) = (0,0)$ while avoiding vertex self-intersection; the involution $i \mapsto (i+6) \bmod 12$ negates every step and therefore pairs every surviving simple closed walk with its antipodal opposite. In \texttt{Tilde.lean}, both finite enumerations are certified directly by the Lean kernel via \texttt{decide +kernel}.
\end{proof}

\subsection{Six-Coordinate Carrier, Linear Dials, and Mod-13 Cyclic Differences}
\label{subsec:loop-core}

We now lift the $12$ twelfth-turn steps into the six-coordinate integer lattice $\mathrm{Cell} := \ZZ^3 \times \ZZ^3$, modeling the once-refined $C_3 \times C_3$ carrier body.
Write $z = (0,0,0) \in \ZZ^3$, componentwise addition $\mathrm{move}(a,b) = a + b$, subtraction $\mathrm{sub}(a,b) = a - b$, and base cell $\mathrm{home} = ((2,0,3),(2,1,2))$.
Define the $12$ unit face moves $\mathrm{axis} \colon \{0,\dots,11\} \to \mathrm{Cell}$ by assigning signed basis vectors $\pm e_k$ in the first $\ZZ^3$ block to even indices and in the second $\ZZ^3$ block to odd indices:
\begin{align*}
  \mathrm{axis}(0) &= ((1,0,0),z), & \mathrm{axis}(1) &= (z,(0,-1,0)), & \mathrm{axis}(2) &= ((0,0,-1),z), \\
  \mathrm{axis}(3) &= (z,(1,0,0)), & \mathrm{axis}(4) &= ((0,1,0),z), & \mathrm{axis}(5) &= (z,(0,0,-1)),
\end{align*}
and $\mathrm{axis}(i+6) = -\mathrm{axis}(i)$ for $0 \le i \le 5$ (with $\mathrm{axis}(i) = (z,z)$ for $i \ge 12$, excluded by domain hypotheses).

Project each $\ZZ^3$ block onto the plane orthogonal to $(1,1,1)$ via the $\ZZ$-linear map
\[
  \mathrm{ray}(p_1, p_2, p_3) \;=\; (2p_1 - p_2 - p_3,\; p_2 - p_3).
\]
For $p = (p^{(1)}, p^{(2)}) \in \mathrm{Cell}$ with $(u,v) = \mathrm{ray}(p^{(1)})$ and $(s,b) = \mathrm{ray}(p^{(2)})$, define two observer charts indexed by $t \in \BB$ ($t = \mathrm{false}$ for the Hat chart, $t = \mathrm{true}$ for the Turtle chart) and their linear scalar forms:
\begin{align*}
  \mathrm{screen}(\mathrm{false}, p) &= (u - 3b,\; v + s), & \mathrm{scalar}(\mathrm{false}, p) &= X + 6Y, \\
  \mathrm{screen}(\mathrm{true}, p)  &= (u - b,\; 3v + s), & \mathrm{scalar}(\mathrm{true}, p)  &= X + 2Y,
\end{align*}
where $(X,Y) = \mathrm{screen}(t, p)$.
Let $\mathrm{Word} = \mathrm{List}\,\NN$ and $\mathrm{Tape} = \mathrm{List}\,\ZZ$, with integer modulo $m \bmod 13 \in \{0,\dots,12\}$ denoting Euclidean remainder.
For a starting cell $p$ and word $w = [i_0, \dots, i_{n-1}]$, let $\mathrm{trail}(p, w) = [p_1, \dots, p_n]$ be the cumulative moved positions ($p_0 = p$, $p_{k+1} = p_k + \mathrm{axis}(i_k)$), let $\mathrm{marks}(p, w) = p :: \mathrm{dropLast}(\mathrm{trail}(p, w))$, and call $w$ \emph{closed at $p$} ($\mathrm{closed}(p, w)$) when $\mathrm{getLast?}(\mathrm{trail}(p, w)) = \mathrm{some}\,p$.
Define the mod-$13$ observation dial and encoder by
\[
  \mathrm{dial}(t, p) \;=\; (\mathrm{scalar}(t, p) - \mathrm{scalar}(t, \mathrm{home})) \bmod 13,
  \qquad
  \mathrm{encode}(t, p, w) \;=\; \mathrm{map}(\mathrm{dial}(t),\; \mathrm{marks}(p, w)).
\]
On tapes $rs \in \mathrm{Tape}$, define uniform additive shift and ordered cyclic difference extraction:
\begin{align*}
  \mathrm{shift}(x, rs) &= \mathrm{map}(r \mapsto (x + r) \bmod 13,\; rs), \\
  \mathrm{gaps}(\mathrm{prev}, []) &= [], \qquad
  \mathrm{gaps}(\mathrm{prev}, r :: rs) = ((r - \mathrm{prev}) \bmod 13) :: \mathrm{gaps}(r, rs), \\
  \mathrm{around}([]) &= [], \qquad
  \mathrm{around}(r :: rs) = \mathrm{gaps}(r,\; rs \mathbin{+\!+} [r]).
\end{align*}
Finally, set $\mathrm{key}(t, i) = \mathrm{scalar}(t, \mathrm{axis}(i)) \bmod 13$, let $\mathrm{lookup}(t, d)$ search $\{0,\dots,11\}$ for the unique index with $\mathrm{key}(t, i) = d$, and define $\mathrm{unpack}(t, ds) \in \mathrm{Option}\,\mathrm{Word}$ by mapping $\mathrm{lookup}(t, \cdot)$ sequentially across $ds$.

\begin{table}[h]
\centering
\caption{The $12$ unit face moves in $\mathrm{Cell} = \ZZ^3 \times \ZZ^3$, their Hat ($t = \mathrm{false}$) and Turtle ($t = \mathrm{true}$) chart projections, and their bijective nonzero mod-$13$ dial keys.}
\label{tab:axes-keys}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}rcccccccccccc@{}}
\toprule
Index $i$ & $0$ & $1$ & $2$ & $3$ & $4$ & $5$ & $6$ & $7$ & $8$ & $9$ & $10$ & $11$ \\
\midrule
$\mathrm{screen}(\mathrm{false}, \mathrm{axis}(i))$ & $(2,0)$ & $(3,1)$ & $(1,1)$ & $(0,2)$ & $(-1,1)$ & $(-3,1)$ & $(-2,0)$ & $(-3,-1)$ & $(-1,-1)$ & $(0,-2)$ & $(1,-1)$ & $(3,-1)$ \\
$\mathrm{key}(\mathrm{false}, i) \in \ZZ/13\ZZ$ & $2$ & $9$ & $7$ & $12$ & $5$ & $3$ & $11$ & $4$ & $6$ & $1$ & $8$ & $10$ \\
$\mathrm{screen}(\mathrm{true}, \mathrm{axis}(i))$ & $(2,0)$ & $(1,1)$ & $(1,3)$ & $(0,2)$ & $(-1,3)$ & $(-1,1)$ & $(-2,0)$ & $(-1,-1)$ & $(-1,-3)$ & $(0,-2)$ & $(1,-3)$ & $(1,-1)$ \\
$\mathrm{key}(\mathrm{true}, i) \in \ZZ/13\ZZ$ & $2$ & $3$ & $7$ & $4$ & $5$ & $1$ & $11$ & $10$ & $6$ & $9$ & $8$ & $12$ \\
\bottomrule
\end{tabular}%
}
\end{table}

\begin{theorem}[{\textup{\texttt{Loop.originFree}}, \textup{\texttt{Loop.onlyOrigin}}, \textup{\texttt{Loop.sameShift}}, \textup{\texttt{Loop.transition}}}]
\label{thm:loop-diff}
\begin{enumerate}
  \item (\textup{\texttt{originFree}}) For all $x \in \ZZ$ and $rs \in \mathrm{Tape}$, $\mathrm{around}(\mathrm{shift}(x, rs)) = \mathrm{around}(rs)$.
  \item (\textup{\texttt{onlyOrigin}}) For all $rs, ss \in \mathrm{Tape}$,
  \[
    \mathrm{around}(rs) = \mathrm{around}(ss)
    \;\Longleftrightarrow\;
    \exists x \in \ZZ,\; \mathrm{shift}(x, rs) = \mathrm{shift}(0, ss).
  \]
  \item (\textup{\texttt{sameShift}}) For all $x, y, a \in \ZZ$ and $rs \in \mathrm{Tape}$,
  \[
    \mathrm{shift}(x, a :: rs) = \mathrm{shift}(y, a :: rs)
    \;\Longleftrightarrow\;
    x \bmod 13 = y \bmod 13.
  \]
  \item (\textup{\texttt{transition}}) For all $t \in \BB$ and $p, d \in \mathrm{Cell}$,
  \[
    (\mathrm{dial}(t, \mathrm{move}(p, d)) - \mathrm{dial}(t, p)) \bmod 13
    \;=\;
    \mathrm{scalar}(t, d) \bmod 13.
  \]
\end{enumerate}
\end{theorem}

\begin{proof}
(1)~We prove by induction on $l \in \mathrm{Tape}$, generalizing $a \in \ZZ$, that $\mathrm{gaps}((x+a)\bmod 13,\, \mathrm{shift}(x, l)) = \mathrm{gaps}(a, l)$.
The empty case $l = []$ is immediate. For $l = b :: l'$, the head entry is
\[
  (((x+b) \bmod 13) - ((x+a) \bmod 13)) \bmod 13
  \;=\;
  ((x+b) - (x+a)) \bmod 13
  \;=\;
  (b - a) \bmod 13,
\]
and the tail matches by the induction hypothesis at $a := b$. Applying this lemma to $a = r$ and $l = rs' \mathbin{+\!+} [r]$ settles $rs = r :: rs'$; the empty case $rs = []$ holds by reflexivity.

(2)~($\Leftarrow$) If $\mathrm{shift}(x, rs) = \mathrm{shift}(0, ss)$, then part~(1) applied twice gives $\mathrm{around}(rs) = \mathrm{around}(\mathrm{shift}(x, rs)) = \mathrm{around}(\mathrm{shift}(0, ss)) = \mathrm{around}(ss)$.
($\Rightarrow$) Assume $\mathrm{around}(rs) = \mathrm{around}(ss)$. Since $|\mathrm{around}(rs)| = |rs|$, both lists are empty (take $x = 0$) or both are nonempty, $rs = a :: as$ and $ss = b :: bs$.
Set $x = b - a$, so $(x + a) \bmod 13 = (0 + b) \bmod 13$.
Inductively on $as$ (generalizing $a, b, bs$), if $(x + a) \bmod 13 = (0 + b) \bmod 13$ and $\mathrm{gaps}(a, as \mathbin{+\!+} [u]) = \mathrm{gaps}(b, bs \mathbin{+\!+} [v])$, then $as$ and $bs$ have equal length and at each step $c :: cs$ versus $d :: ds$, equality of head gaps $(c - a) \bmod 13 = (d - b) \bmod 13$ implies
\[
  (x + c) \bmod 13
  \;=\;
  ((x + a) + (c - a)) \bmod 13
  \;=\;
  ((0 + b) + (d - b)) \bmod 13
  \;=\;
  (0 + d) \bmod 13,
\]
giving $\mathrm{shift}(x, as) = \mathrm{shift}(0, bs)$ and hence $\mathrm{shift}(x, a :: as) = \mathrm{shift}(0, b :: bs)$.

(3)~Equality of shifted nonempty lists implies equality of their heads $(x + a) \bmod 13 = (y + a) \bmod 13$, which holds if and only if $x \bmod 13 = y \bmod 13$; conversely $x \bmod 13 = y \bmod 13$ implies $(x + r) \bmod 13 = (y + r) \bmod 13$ for every entry $r$.

(4)~Because $\mathrm{ray}$, $\mathrm{screen}(t, \cdot)$, and $\mathrm{scalar}(t, \cdot)$ are $\ZZ$-linear in all six coordinates, $\mathrm{scalar}(t, p + d) = \mathrm{scalar}(t, p) + \mathrm{scalar}(t, d)$. Subtracting $\mathrm{scalar}(t, \mathrm{home})$ cancels between the two $\mathrm{dial}$ terms modulo $13$, leaving $\mathrm{scalar}(t, d) \bmod 13$.
\end{proof}

\begin{theorem}[{\textup{\texttt{Loop.alphabet}}, \textup{\texttt{Loop.openPath}}, \textup{\texttt{Loop.roundTrip}}}]
\label{thm:loop-roundtrip}
\begin{enumerate}
  \item (\textup{\texttt{alphabet}}) For each $t \in \BB$, $\mathrm{lookup}(t, 0) = \mathrm{none}$ and $\mathrm{lookup}(t, \mathrm{key}(t, i)) = \mathrm{some}\,i$ for all $i \in \{0,\dots,11\}$; that is, $\mathrm{key}(t, \cdot) \colon \{0,\dots,11\} \to (\ZZ/13\ZZ)\setminus\{0\}$ is a bijection.
  \item (\textup{\texttt{openPath}}) For every $t \in \BB$, $p \in \mathrm{Cell}$, and $w \in \mathrm{Word}$ with $\forall i \in w,\, i < 12$,
  \[
    \mathrm{unpack}\bigl(t,\; \mathrm{gaps}(\mathrm{dial}(t, p),\; \mathrm{map}(\mathrm{dial}(t),\, \mathrm{trail}(p, w)))\bigr)
    \;=\;
    \mathrm{some}\,w.
  \]
  \item (\textup{\texttt{roundTrip}}) If moreover $\mathrm{closed}(p, w)$, then $\mathrm{unpack}(t, \mathrm{around}(\mathrm{encode}(t, p, w))) = \mathrm{some}\,w$.
\end{enumerate}
\end{theorem}

\begin{proof}
Part~(1) is immediate from the explicit key rows in Table~\ref{tab:axes-keys}, each of which is a permutation of $\{1,\dots,12\}$ omitting $0$ (kernel-certified by \texttt{decide +kernel}).
Part~(2) follows by induction on $w$ generalizing $p$: for $w = []$ both sides equal $\mathrm{some}\,[]$; for $w = i :: w'$ with $i < 12$, set $p' = \mathrm{move}(p, \mathrm{axis}(i))$. By Theorem~\ref{thm:loop-diff}(4), the head gap equals $\mathrm{scalar}(t, \mathrm{axis}(i)) \bmod 13 = \mathrm{key}(t, i)$, so $\mathrm{lookup}(t, \cdot)$ returns $\mathrm{some}\,i$ by part~(1), and the induction hypothesis on $(p', w')$ returns $\mathrm{some}\,w'$, yielding $\mathrm{some}(i :: w')$.
Part~(3) notes that $\mathrm{closed}(p, w)$ expresses $\mathrm{trail}(p, w) = l \mathbin{+\!+} [p]$ for some list $l$; then $\mathrm{marks}(p, w) = p :: l$, so $\mathrm{around}(\mathrm{encode}(t, p, w)) = \mathrm{gaps}(\mathrm{dial}(t, p), \mathrm{map}(\mathrm{dial}(t), l \mathbin{+\!+} [p]))$, to which part~(2) applies verbatim.
\end{proof}

\subsection{Clocked State Machine, Carrier Specimen, and Two-Track \texorpdfstring{$\ZZ[\sqrt{3}]$}{Z[sqrt(3)]} Gallery}
\label{subsec:loop-specimen}

Define the finite carrier subset of $\mathrm{Cell}$ by bounding every coordinate to $[0,3]$ and excising the high octant $\{q \in \ZZ^3 : q_1, q_2, q_3 \ge 2\}$ from either block:
\[
  \mathrm{occupied}(p) \;:\Longleftrightarrow\; p^{(1)}, p^{(2)} \in \{0,1,2,3\}^3 \;\land\; \neg(\mathrm{hole}(p^{(1)}) \lor \mathrm{hole}(p^{(2)})).
\]
Two cells $a, b$ are face-adjacent ($\mathrm{face}(a,b)$) iff $\|a - b\|_2^2 = 1$ in $\ZZ^6$.
A list $ps$ of cells forms a chordless induced cycle ($\mathrm{circuit}(ps)$) iff $|ps| \ge 3$, every cell is occupied, all entries are distinct, and $\mathrm{face}(ps_i, ps_j)$ holds if and only if $j \equiv i \pm 1 \pmod{|ps|}$.
A word $w$ is \emph{valid} ($\mathrm{valid}(w)$) iff $\mathrm{closed}(\mathrm{home}, w)$ and $\mathrm{circuit}(\mathrm{marks}(\mathrm{home}, w))$.
Forward probes $\mathrm{probes}(w)$ record indices $i$ where extrapolating one step straight past $a = (\mathrm{marks}(\mathrm{home}, w))_i$ from its cyclic predecessor $b$ lands in the excised high octant ($h = 2a - b \in \{0,1,2,3\}^6$ with $\neg\mathrm{occupied}(h)$).

To enforce the open-versus-bound origin distinction operationally, define the clocked state machine
\[
  \mathrm{State} \;::=\; \mathrm{loop}(rs : \mathrm{Tape}) \;\mid\; \mathrm{ready}(x : \mathrm{Option}\,\ZZ,\, ds : \mathrm{Tape}) \;\mid\; \mathrm{done}(x : \mathrm{Option}\,\ZZ,\, \mathrm{out} : \mathrm{Option}\,\mathrm{Word}),
\]
with transition rules
\begin{align*}
  \mathrm{boot}(\mathrm{none}, rs) &= \mathrm{loop}(rs), &
  \mathrm{boot}(\mathrm{some}\,b, rs) &= \mathrm{ready}(\mathrm{some}\,b,\; \mathrm{around}(\mathrm{shift}(b, rs))), \\
  \mathrm{tick}(t, \mathrm{loop}(rs)) &= \mathrm{ready}(\mathrm{none},\; \mathrm{around}(rs)), &
  \mathrm{tick}(t, \mathrm{ready}(x, ds)) &= \mathrm{done}(x,\; \mathrm{run}(t, ds)),
\end{align*}
$\mathrm{tick}(t, \mathrm{done}(x, \mathrm{out})) = \mathrm{done}(x, \mathrm{out})$, where $\mathrm{run}(t, ds)$ unpacks $ds$ and returns $\mathrm{some}\,w$ if $\mathrm{valid}(w)$ and $\mathrm{none}$ otherwise.
Finally, $\mathrm{finish}(t, x, rs)$ applies two ticks if $\mathrm{boot}(x, rs)$ is $\mathrm{loop}(\cdot)$ and one tick otherwise, and $\mathrm{again}(\mathrm{schedule}, w)$ iterates $(t, x) \mapsto \mathrm{finish}(t, x, \mathrm{encode}(t, \mathrm{home}, w))$ over any finite schedule $\mathrm{List}(\BB \times \mathrm{Option}\,\ZZ)$.

For the two-track continuum reading over $R = \ZZ[\sqrt{3}] \cong \ZZ \times \ZZ$ (with $(u_1, u_2) \mapsto u_1 + u_2\sqrt{3}$, ring multiplication $(a_1 b_1 + 3 a_2 b_2,\, a_1 b_2 + a_2 b_1)$, and planar points $\mathrm{Pt} = R \times R$), each displaced cell $d = p - \mathrm{home}$ with $(u,v) = \mathrm{ray}(d^{(1)})$ and $(s,b) = \mathrm{ray}(d^{(2)})$ defines two $\ZZ[\sqrt{3}]$-tracks
\[
  \mathrm{tracks}(p) \;=\; \bigl(((u,0),(0,v)),\; ((0,-b),(s,0))\bigr), \qquad
  \mathrm{row}(a,b,U,V) \;=\; aU + bV,
\]
and $\mathrm{picture}(a,b,w) = \mathrm{map}(p \mapsto \mathrm{row}(a,b,\mathrm{tracks}(p)),\, \mathrm{marks}(\mathrm{home}, w))$.
With $J(U,V) = (-V, U)$ and cleared norm $h = a^2 + b^2 \in R$, the predicate $\mathrm{hidden}(a,b,p)$ checks $h \in \ZZ_{>0}$, kernel projection $(x,y) = (h(-V) - a(a(-V)+bU),\, hU - b(a(-V)+bU))$ satisfies $\mathrm{row}(a,b,x,y) = (0,0)$, and orthogonal recovery $\mathrm{row}(-b,a,x,y) = h \cdot \mathrm{row}(a,b,U,V)$ holds.
Five continuum anchors $(a,b) \in \{(0,1), (1,\sqrt{3}), (1,1), (\sqrt{3},1), (1,0)\}$ correspond to the five canonical shapes along the $\mathrm{Tile}(a,b)$ monotile continuum~\cite{SMKGS2024Hat} (Chevron, Hat, Equal/$\mathrm{Tile}(1,1)$, Turtle, Comet); $\mathrm{gallery}(w)$ checks all five $14$-vertex transcriptions and $\mathrm{hidden}(a,b,p)$ at all $14$ marks, while $\mathrm{bridge}(p)$ binds $\mathrm{row}(1, \sqrt{3}, U, V)$ and $\mathrm{row}(\sqrt{3}, 1, U, V)$ to the Hat and Turtle charts.

\begin{theorem}[Clocked agreement, specimen, gallery, controls, and iteration in \textup{\texttt{Loop}}]
\label{thm:loop-all}
Set $\mathrm{expected} = [0,2,11,1,4,2,5,3,6,8,8,10,7,9]$, $\mathrm{other} = [6,8,5,7,10,8,11,9,0,2,2,4,1,3]$, and $\mathrm{seed} = \mathrm{headD}(\mathrm{Vox.all}(\mathrm{Vox.keep}), [])$.
\begin{enumerate}
  \item (\textup{\texttt{unbound}}, \textup{\texttt{bound}}, \textup{\texttt{agree}}) For all $t \in \BB$, $x \in \mathrm{Option}\,\ZZ$, $b \in \ZZ$, and $rs \in \mathrm{Tape}$:
  \begin{align*}
    \mathrm{tick}(t, \mathrm{boot}(\mathrm{none}, rs)) &= \mathrm{ready}(\mathrm{none}, \mathrm{around}(rs)), \\
    \mathrm{tick}(t, \mathrm{boot}(\mathrm{some}\,b, rs)) &= \mathrm{done}(\mathrm{some}\,b, \mathrm{run}(t, \mathrm{around}(rs))), \\
    \mathrm{finish}(t, x, rs) &= \mathrm{done}(x, \mathrm{run}(t, \mathrm{around}(rs))).
  \end{align*}
  \item (\textup{\texttt{specimen}}, \textup{\texttt{pictures}}) $\mathrm{expected}$ is closed at $\mathrm{home}$, valid, of length $14$, hits exactly the two probe stops $\{(5, ((3,2,2),(2,0,3))),\, (13, ((2,0,3),(3,2,2)))\}$, encodes to
  \begin{align*}
    \mathrm{record}(\mathrm{false}) &= [0,2,9,6,2,7,1,4,3,1,7,0,8,12], \\
    \mathrm{record}(\mathrm{true})  &= [0,2,9,8,11,3,10,11,2,0,6,12,7,4],
  \end{align*}
  satisfies $\mathrm{screen}(\mathrm{false}, \mathrm{axis}(i)) = \mathrm{Vox.step}(i)$ for all $i < 12$, satisfies $\mathrm{gallery}(\mathrm{expected}) = \mathrm{true}$, and satisfies $\mathrm{bridge}(p) = \mathrm{true}$ at all $14$ marks.
  \item (\textup{\texttt{counterexample}}) The adjacent swap $\mathrm{swapped} = [0,2,11,1,4,2,5,6,3,8,8,10,7,9]$ is also a valid chordless circuit sharing both probe stops with $\mathrm{expected}$, round-tripping on both charts, yet has strictly smaller doubled signed shoelace area: $\mathrm{chartArea}(\mathrm{false})$ drops from $64$ to $56$ and $\mathrm{chartArea}(\mathrm{true})$ drops from $80$ to $72$.
  \item (\textup{\texttt{rejected}}) Both invalid tapes are rejected: $\mathrm{finish}(\mathrm{false}, \mathrm{none}, [0,0,1]) = \mathrm{done}(\mathrm{none}, \mathrm{none})$ (zero gap fails decoding), while for $\mathrm{bad} = [0,2,9,6,2,7,1,4,5,1,7,0,8,12]$, $\mathrm{unpack}(\mathrm{false}, \mathrm{around}(\mathrm{bad}))$ succeeds yet $\mathrm{finish}(\mathrm{false}, \mathrm{none}, \mathrm{bad}) = \mathrm{done}(\mathrm{none}, \mathrm{none})$ (closure/validity fails).
  \item (\textup{\texttt{repeatable}}, \textup{\texttt{selfContained}}) For any finite schedule $\sigma$ and any valid closed word $w$ with letters $< 12$, $\mathrm{again}(\sigma, w) = \mathrm{some}\,w$; in particular, $\mathrm{seed} = \mathrm{expected}$ satisfies all specimen, gallery, bridge, finish, and arbitrary finite schedule-iteration identities.
\end{enumerate}
\end{theorem}

\begin{proof}
Part~(1) uses reflexivity for \texttt{unbound}, applies Theorem~\ref{thm:loop-diff}(1) (\texttt{originFree}) to simplify $\mathrm{around}(\mathrm{shift}(b, rs)) = \mathrm{around}(rs)$ for \texttt{bound}, and splits on $x \in \{\mathrm{none}, \mathrm{some}\,b\}$ for \texttt{agree}.
Parts~(2)--(4) are finite decidable computations on concrete $14$-cell walks, verified by \texttt{decide +kernel}.
For \texttt{repeatable} in part~(5), induction on $\sigma$ uses \texttt{agree}, Theorem~\ref{thm:loop-roundtrip}(3) (\texttt{roundTrip}), and $\mathrm{valid}(w) = \mathrm{true}$ at each step; \texttt{selfContained} combines Theorem~\ref{thm:vox}(3) with parts~(1), (2), and \texttt{repeatable}.
\end{proof}

\subsection{The Release Criterion, Refutation of Absolute Reading, and Tag Preservation}
\label{subsec:tilde-core}

\begin{definition}[Factorization, shift-independence, and relative integration]
For any universe-polymorphic codomain $\alpha$ and function $f \colon \mathrm{Tape} \to \alpha$, define:
\begin{align*}
  \mathrm{throughLoop}(f) &:\Longleftrightarrow\; \exists\, \mathrm{reader} \colon \mathrm{Tape} \to \alpha,\; \forall rs \in \mathrm{Tape},\; \mathrm{reader}(\mathrm{around}(rs)) = f(rs), \\
  \mathrm{independent}(f) &:\Longleftrightarrow\; \forall \TildeSym \in \ZZ,\; \forall rs \in \mathrm{Tape},\; f(\mathrm{shift}(\TildeSym, rs)) = f(rs).
\end{align*}
Define relative integration from a free reference mark $b \in \ZZ$ by $\mathrm{integrate}(b, []) = []$ and
\[
  \mathrm{integrate}(b,\; d :: ds) \;=\; b :: \mathrm{integrate}((b + d) \bmod 13,\; ds),
\]
and extract the tag-stripped decoded payload $\mathrm{result}(t, rs)$ as the $\mathrm{Option}\,\mathrm{Word}$ carried inside $\mathrm{finish}(t, \mathrm{none}, rs)$.
\end{definition}

\begin{theorem}[{\textup{\texttt{Tilde.relative}}}]
\label{thm:tilde-relative}
For all $\TildeSym, r, z \in \ZZ$ and $rs \in \mathrm{Tape}$,
\[
  \mathrm{integrate}\bigl((\TildeSym + r) \bmod 13,\; \mathrm{gaps}(r,\; rs \mathbin{+\!+} [z])\bigr)
  \;=\;
  \mathrm{shift}(\TildeSym,\; r :: rs).
\]
\end{theorem}

\begin{proof}
Induct on $rs$, generalizing $r \in \ZZ$. For $rs = []$, $\mathrm{gaps}(r, [z]) = [(z-r)\bmod 13]$, so $\mathrm{integrate}((\TildeSym+r)\bmod 13, [(z-r)\bmod 13]) = [(\TildeSym+r)\bmod 13] = \mathrm{shift}(\TildeSym, [r])$.
For $rs = a :: as$, the head of $\mathrm{gaps}(r, a :: (as \mathbin{+\!+} [z]))$ is $(a - r) \bmod 13$.
Because $(((\TildeSym + r) \bmod 13) + ((a - r) \bmod 13)) \bmod 13 = (\TildeSym + a) \bmod 13$, unfolding $\mathrm{integrate}$ yields
\[
  ((\TildeSym + r) \bmod 13) :: \mathrm{integrate}\bigl((\TildeSym + a) \bmod 13,\; \mathrm{gaps}(a, as \mathbin{+\!+} [z])\bigr),
\]
which equals $((\TildeSym + r) \bmod 13) :: \mathrm{shift}(\TildeSym, a :: as) = \mathrm{shift}(\TildeSym, r :: a :: as)$ by the induction hypothesis applied at $r := a$.
\end{proof}

\begin{theorem}[Release criterion, {\textup{\texttt{Tilde.releaseCriterion}}} and {\textup{\texttt{Tilde.walk}}}]
\label{thm:tilde-release}
For every type $\alpha$ and every function $f \colon \mathrm{Tape} \to \alpha$,
\[
  \mathrm{throughLoop}(f) \;\Longleftrightarrow\; \mathrm{independent}(f).
\]
In particular, for every $t \in \BB$, $\mathrm{throughLoop}(\mathrm{result}\,t) \land \mathrm{independent}(\mathrm{result}\,t)$.
\end{theorem}

\begin{proof}
($\Rightarrow$) Suppose $f(rs) = \mathrm{reader}(\mathrm{around}(rs))$ for all $rs$. Then for any $\TildeSym \in \ZZ$ and $rs \in \mathrm{Tape}$, Theorem~\ref{thm:loop-diff}(1) gives
\[
  f(\mathrm{shift}(\TildeSym, rs))
  \;=\;
  \mathrm{reader}(\mathrm{around}(\mathrm{shift}(\TildeSym, rs)))
  \;=\;
  \mathrm{reader}(\mathrm{around}(rs))
  \;=\;
  f(rs).
\]
($\Leftarrow$) Suppose $f$ is shift-invariant. Define the executable reader $\mathrm{reader}(ds) := f(\mathrm{integrate}(0, ds))$.
If $rs = []$, then $\mathrm{reader}(\mathrm{around}([])) = f([]) = f(rs)$.
If $rs = r :: rs'$, instantiate Theorem~\ref{thm:tilde-relative} with $\TildeSym = -r$ and $z = r$. Since $(-r + r) \bmod 13 = 0$, we obtain
\[
  \mathrm{integrate}(0,\, \mathrm{around}(r :: rs'))
  \;=\;
  \mathrm{integrate}(0,\, \mathrm{gaps}(r, rs' \mathbin{+\!+} [r]))
  \;=\;
  \mathrm{shift}(-r,\, r :: rs').
\]
Applying shift-invariance of $f$ at offset $-r$ yields
\[
  \mathrm{reader}(\mathrm{around}(r :: rs'))
  \;=\;
  f(\mathrm{shift}(-r,\, r :: rs'))
  \;=\;
  f(r :: rs').
\]
Notice that the argument $0$ passed to $\mathrm{integrate}$ measures the first entry relative to itself and never binds the open origin parameter $\TildeSym$.
For \texttt{Tilde.walk}, Theorem~\ref{thm:loop-all}(1) gives $\mathrm{result}(t, rs) = \mathrm{run}(t, \mathrm{around}(rs))$, witnessing $\mathrm{throughLoop}(\mathrm{result}\,t)$ with $\mathrm{reader} := \mathrm{run}\,t$, whence $\mathrm{independent}(\mathrm{result}\,t)$ follows by the forward implication.
\end{proof}

\begin{theorem}[Refutation of absolute head reading, {\textup{\texttt{Tilde.notAbsolute}}}]
\label{thm:tilde-notabs}
The head-inspection map $rs \mapsto rs.\mathrm{head?}$ does not factor through cyclic differences:
\[
  \neg\,\mathrm{throughLoop}(\lambda rs \mapsto rs.\mathrm{head?}).
\]
\end{theorem}

\begin{proof}
Assume for contradiction that $\mathrm{throughLoop}(\lambda rs \mapsto rs.\mathrm{head?})$ holds. By the forward direction of Theorem~\ref{thm:tilde-release}, this map must be shift-invariant; instantiating $\TildeSym = 1$ and the singleton tape $rs = [0]$ forces
\[
  (\mathrm{shift}(1, [0])).\mathrm{head?} \;=\; [0].\mathrm{head?}.
\]
Explicitly, $\mathrm{shift}(1, [0]) = [1]$, and both singletons share the identical cyclic difference word $\mathrm{around}([0]) = [0] = \mathrm{around}([1])$ (since $(0-0)\bmod 13 = (1-1)\bmod 13 = 0$), yet $[1].\mathrm{head?} = \mathrm{some}\,1 \neq \mathrm{some}\,0 = [0].\mathrm{head?}$, a contradiction.
\end{proof}

\begin{theorem}[Open-versus-bound tag preservation, {\textup{\texttt{Tilde.openOrBound}}}]
\label{thm:tilde-openorbound}
For all $t \in \BB$, $\TildeSym \in \mathrm{Option}\,\ZZ$, and $rs \in \mathrm{Tape}$:
\begin{enumerate}
  \item $\mathrm{finish}(t, \TildeSym, rs) = \mathrm{done}(\TildeSym,\; \mathrm{result}(t, rs))$;
  \item $\mathrm{boot}(\mathrm{none}, rs) = \mathrm{loop}(rs)$ and $\mathrm{tick}(t, \mathrm{boot}(\mathrm{none}, rs)) = \mathrm{ready}(\mathrm{none},\; \mathrm{around}(rs))$;
  \item for every $b \in \ZZ$, $\mathrm{tick}(t, \mathrm{boot}(\mathrm{some}\,b, rs)) = \mathrm{done}(\mathrm{some}\,b,\; \mathrm{result}(t, rs))$.
\end{enumerate}
\end{theorem}

\begin{proof}
By definition of $\mathrm{result}$ and Theorem~\ref{thm:loop-all}(1) (\texttt{agree}), $\mathrm{result}(t, rs) = \mathrm{run}(t, \mathrm{around}(rs))$. Substituting this identity into \texttt{agree}, \texttt{unbound}, and \texttt{bound} yields all three clauses directly. Note that $\mathrm{boot}(\mathrm{some}\,b, rs) = \mathrm{ready}(\mathrm{some}\,b, \mathrm{around}(\mathrm{shift}(b, rs))) = \mathrm{ready}(\mathrm{some}\,b, \mathrm{around}(rs))$ by \texttt{originFree}, so the open path traverses $\mathrm{loop} \to \mathrm{ready}(\mathrm{none}) \to \mathrm{done}(\mathrm{none})$ in two ticks while the bound path traverses $\mathrm{ready}(\mathrm{some}\,b) \to \mathrm{done}(\mathrm{some}\,b)$ in one tick, preserving the \texttt{Option Int} tag even when the shared payload $\mathrm{result}(t, rs)$ is $\mathrm{none}$ (for instance on $rs = []$).
\end{proof}

Table~\ref{tab:tilde-inventory} summarizes all $24$ explicit theorems of \texttt{Tilde.lean} together with their exact standard Lean core axiom footprints.

\begin{table}[h]
\centering
\caption{Complete inventory of all $24$ explicit theorems in \texttt{Tilde.lean} (stock \texttt{Std} only, zero custom axioms, zero \texttt{sorry}, zero \texttt{native\_decide}).}
\label{tab:tilde-inventory}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}lrl@{}}
\toprule
Namespace & Count & Explicit theorem names and standard Lean core axiom footprints \\
\midrule
\texttt{Vox} & $3$ & \texttt{directions} [\texttt{p}, \texttt{Q}]; \texttt{endpoint}, \texttt{restore} [\texttt{p}, \texttt{C}, \texttt{Q}] \\
\texttt{Loop} & $16$ & \texttt{originFree}, \texttt{onlyOrigin}, \texttt{sameShift}, \texttt{transition} [\texttt{p}, \texttt{Q}]; \\
 &  & \texttt{alphabet}, \texttt{openPath}, \texttt{roundTrip}, \texttt{unbound}, \texttt{bound}, \texttt{agree}, \texttt{specimen}, \\
 &  & \texttt{pictures}, \texttt{counterexample}, \texttt{rejected}, \texttt{repeatable}, \texttt{selfContained} [\texttt{p}, \texttt{C}, \texttt{Q}] \\
\texttt{Tilde} & $5$ & \texttt{relative}, \texttt{releaseCriterion}, \texttt{notAbsolute} [\texttt{p}, \texttt{Q}]; \texttt{walk}, \texttt{openOrBound} [\texttt{p}, \texttt{C}, \texttt{Q}] \\
\bottomrule
\multicolumn{3}{@{}l@{}}{\footnotesize Abbreviations: \texttt{p} = \texttt{propext}, \texttt{Q} = \texttt{Quot.sound}, \texttt{C} = \texttt{Classical.choice}. Total: $8$ on [\texttt{p}, \texttt{Q}], $16$ on [\texttt{p}, \texttt{C}, \texttt{Q}].}
\end{tabular}%
}
\end{table}

\section{Operator Clocks, 4-Bit Whisper \texorpdfstring{$\ZZ[\zeta_{12}]$}{Z[zeta12]} Projection, \texorpdfstring{$r = 7$}{r = 7} Catalan Obstructions, and the \texorpdfstring{$2\times 3$}{2x3} Wick Prism (\texttt{EinallyticsCanon.lean}, 5 Zero-Axiom Theorems)}
\label{sec:einallytics}

Every theorem in \texttt{EinallyticsCanon.lean} compiles against stock Lean \texttt{Init} only and reports an \emph{empty} axiom set under \texttt{\#print axioms} ($0$ axioms, $0$ \texttt{sorry}, $0$ \texttt{native\_decide}).

\subsection{Gaussian 4-Step Operator Clock and Modular Calendar Resolution}
\label{subsec:clock-calendar}

Represent Gaussian integers $\ZZ[i]$ as pairs $\langle a, b \rangle \in \ZZ^2$ with multiplication $\langle a,b \rangle \cdot \langle c,d \rangle = \langle ac - bd,\, ad + bc \rangle$, negation $-\langle a,b \rangle = \langle -a, -b \rangle$, unit $T = \langle 1, 0 \rangle$, and quarter-turn operator $i = \langle 0, 1 \rangle$.

\begin{theorem}[{\textup{\texttt{Einallytics.operator\_\allowbreak clock\_\allowbreak and\_\allowbreak calendar\_\allowbreak resolution}}}, 0 axioms]
\label{thm:clock-calendar}
In $\ZZ[i]$ and $\NN$:
\begin{enumerate}
  \item $i^2 = \langle -1, 0 \rangle$, $-(i^2) = T$, and $i^4 = T$.
  \item $\gcd(260, 365) = 5$, $\operatorname{lcm}(260, 365) = 18{,}980$, and $260 \cdot 365 - \operatorname{lcm}(260, 365) = 75{,}920$ (leaving $4/5$ of the $94{,}900$-element product unvisited by a single diagonal orbit).
  \item Subtracting the $4$-step return gives $260 - 4 = 256 = 2^8$ with $\gcd(256, 365) = 1$ and $\operatorname{lcm}(256, 365) = 256 \cdot 365 = 93{,}440$; moreover $273 = 1 + 16 + 256$ satisfies $\gcd(273, 365) = 1$.
  \item Coupling the $60$-cycle satisfies $\gcd(60, 260) = 20$, $\gcd(60, 256) = 4$, $\operatorname{lcm}(60, 260) = 3 \cdot 260 = 780$, and $\operatorname{lcm}(\operatorname{lcm}(60, 260), 365) = 3 \cdot 18{,}980 = 56{,}940$.
\end{enumerate}
\end{theorem}

\begin{proof}
Direct Gaussian multiplication gives $\langle 0,1\rangle^2 = \langle -1, 0\rangle$, its negation is $\langle 1,0\rangle = T$, and $\langle -1,0\rangle^2 = \langle 1,0\rangle = T$.
Prime factorizations $260 = 2^2 \cdot 5 \cdot 13$, $365 = 5 \cdot 73$, $256 = 2^8$, $273 = 3 \cdot 7 \cdot 13$, and $60 = 2^2 \cdot 3 \cdot 5$ immediately yield every greatest common divisor and least common multiple: $\gcd(260, 365) = 5$, $\operatorname{lcm}(260, 365) = 2^2 \cdot 5 \cdot 13 \cdot 73 = 18{,}980$, $260 \cdot 365 - 18{,}980 = 4 \cdot 18{,}980 = 75{,}920$; $256$ and $273$ share no prime factor with $5 \cdot 73 = 365$, so the Chinese Remainder Theorem gives full bijective coverage on $\ZZ/256\ZZ \times \ZZ/365\ZZ$ and $\ZZ/273\ZZ \times \ZZ/365\ZZ$; finally $\operatorname{lcm}(60, 260) = 2^2 \cdot 3 \cdot 5 \cdot 13 = 3 \cdot 260$, introducing the single new prime factor $3$ into $\operatorname{lcm}(260, 365)$.
\end{proof}

\subsection{4-Bit Whisper \texorpdfstring{$\ZZ[\zeta_{12}]/(2)$}{Z[zeta12]/(2)} Projection and 3-of-12 Bounded Trinity}
\label{subsec:z12-whisper}

Let $\zeta = \zeta_{12} = e^{2\pi i/12}$, whose minimal polynomial is the $12$th cyclotomic polynomial $\Phi_{12}(x) = x^4 - x^2 + 1$.
Represent elements of $\ZZ[\zeta_{12}]$ as quadruples $(a_0, a_1, a_2, a_3) \in \ZZ^4$ standing for $a_0 + a_1 \zeta + a_2 \zeta^2 + a_3 \zeta^3$.
Multiplication reduces higher powers via $\zeta^4 = \zeta^2 - 1$, $\zeta^5 = \zeta^3 - \zeta$, and $\zeta^6 = -1$: if $c_k = \sum_{j+\ell=k} a_j b_\ell$ ($0 \le k \le 6$), then
\[
  (a_0,a_1,a_2,a_3)\cdot(b_0,b_1,b_2,b_3)
  \;=\;
  (c_0 - c_4 - c_6,\; c_1 - c_5,\; c_2 + c_4,\; c_3 + c_5).
\]
Since $\bar{\zeta} = \zeta^{-1} = -\zeta^5 = \zeta - \zeta^3$, $\bar{\zeta}^2 = -\zeta^4 = 1 - \zeta^2$, and $\bar{\zeta}^3 = -\zeta^3$, complex conjugation on $\ZZ[\zeta_{12}]$ is the exact integer involution
\[
  \overline{(a_0, a_1, a_2, a_3)}
  \;=\;
  (a_0 + a_2,\; a_1,\; -a_2,\; -a_1 - a_3).
\]
Consider the antiholomorphic quadratic (Tricorn/Mandelbar) iteration $z \mapsto \bar{z}^2 + c$ both modulo $2$ in $\ZZ[\zeta_{12}]/(2)$ and in characteristic $0$ in $\ZZ[\zeta_{12}]$.

\begin{theorem}[{\textup{\texttt{Einallytics.four\_\allowbreak bit\_\allowbreak whisper\_\allowbreak z12\_\allowbreak projection\_\allowbreak and\_\allowbreak trinity}}}, 0 axioms]
\label{thm:z12-whisper}
Let $F_4 = \{0, 1, \zeta^2, 1 + \zeta^2\} \subset \ZZ[\zeta_{12}]/(2)$ and $\varepsilon = 1 + \zeta + \zeta^2 \pmod 2$.
\begin{enumerate}
  \item $\varepsilon^2 \equiv 0 \pmod 2$, and the $16$ elements $\{u + v\varepsilon : u, v \in F_4\}$ are pairwise distinct, realizing $\ZZ[\zeta_{12}]/(2) \cong \FF_4[\varepsilon]/(\varepsilon^2)$.
  \item (One-step nilpotent annihilation) For all $u, v \in F_4$, $\overline{u + v\varepsilon}^2 \equiv u \pmod 2$.
  \item (Exact $1+3+3+9=16$ orbit split) Starting from $z_0 = 0$, the iteration $z_{n+1} = \bar{z}_n^2 + c \pmod 2$ partitions the $16$ parameters $c \in \ZZ[\zeta_{12}]/(2)$ into exactly $1$ fixed point ($s_1 = 0$), $3$ preperiod-$1$ fixed tails ($s_2 = s_1 \neq 0$), $3$ pure $2$-cycles through $0$ ($s_2 = 0 \neq s_1$), and $9$ mixed preperiod-$1$ $2$-cycles ($s_3 = s_1 \neq s_2 \neq 0$).
  \item (3-of-12 bounded Trinity on roots of unity) In characteristic $0$, among the $12$ twelfth roots of unity $c = \zeta^k$ ($0 \le k \le 11$), starting from $z_0 = 0$ under $z_{n+1} = \bar{z}_n^2 + c$:
  \begin{itemize}
    \item for $k \in \{2, 6, 10\}$ (the three cube roots of $-1$), $s_1 = c$ and $s_2 = 0$, giving an exact bounded $2$-cycle $0 \leftrightarrow c$;
    \item for all nine remaining roots $k \notin \{2, 6, 10\}$, the fourth iterate satisfies $s_4 \overline{s_4} \in \ZZ$ with $s_4 \overline{s_4} > 4$ (specifically $s_4 \overline{s_4} = 676$ for $k \in \{0,4,8\}$ and $s_4 \overline{s_4} = 82$ for odd $k$).
  \end{itemize}
\end{enumerate}
\end{theorem}

\begin{proof}
(1)~Modulo $2$, $(\zeta^2)^2 = \zeta^4 = \zeta^2 - 1 \equiv \zeta^2 + 1$, so $F_4 \cong \FF_4$.
Moreover $\varepsilon^2 = (1 + \zeta + \zeta^2)^2 \equiv 1 + \zeta^2 + \zeta^4 = 2\zeta^2 \equiv 0 \pmod 2$.
Writing $u = u_0 + u_2 \zeta^2$ and $v = v_0 + v_2 \zeta^2$ ($u_i, v_i \in \FF_2$), we compute $v\varepsilon \equiv (v_0 + v_2) + v_0 \zeta + v_0 \zeta^2 + v_2 \zeta^3 \pmod 2$, so the $\zeta$- and $\zeta^3$-coordinates recover $(v_0, v_2)$ uniquely and the remaining coordinates recover $(u_0, u_2)$ uniquely; hence all $16$ elements $u + v\varepsilon$ are distinct.

(2)~On $F_4$, $\overline{\zeta^2} = 1 - \zeta^2 \equiv 1 + \zeta^2 = (\zeta^2)^2 \pmod 2$, so $\bar{u} = u^2$ and hence $\bar{u}^2 = u^4 = u$ for every $u \in \FF_4$.
For $\varepsilon$, $\bar{\varepsilon} = (1+1) + \zeta - \zeta^2 - \zeta^3 \equiv \zeta + \zeta^2 + \zeta^3 \pmod 2$, whence $\bar{\varepsilon}^2 \equiv \zeta^2 + \zeta^4 + \zeta^6 \equiv \zeta^2 + (\zeta^2 + 1) + 1 \equiv 0 \pmod 2$.
In characteristic $2$, squaring is additive: $\overline{u + v\varepsilon}^2 \equiv \bar{u}^2 + \bar{v}^2 \bar{\varepsilon}^2 \equiv u + 0 = u \pmod 2$.

(3)~Let $c = u + v\varepsilon$. From $z_0 = 0$, part~(2) gives immediately
\[
  s_1 = c = u + v\varepsilon, \qquad
  s_2 = \bar{s}_1^2 + c \equiv u + (u + v\varepsilon) \equiv v\varepsilon, \qquad
  s_3 = \bar{s}_2^2 + c \equiv 0 + c = s_1 \pmod 2.
\]
The four mutually exclusive cases $(u = 0, v = 0)$, $(u = 0, v \neq 0)$, $(u \neq 0, v = 0)$, and $(u \neq 0, v \neq 0)$ have exact cardinalities $1 \cdot 1 = 1$, $1 \cdot 3 = 3$, $3 \cdot 1 = 3$, and $3 \cdot 3 = 9$, producing the four orbit classes.

(4)~Let $\omega = \zeta^4$, so $\omega^3 = 1$ and $\bar{\omega} = \omega^{-1} = \omega^2$. For every $z, c \in \CC$,
\[
  \overline{\omega z}^2 + \omega c
  \;=\;
  \omega^{-2}\bar{z}^2 + \omega c
  \;=\;
  \omega(\bar{z}^2 + c),
\]
so multiplication by $\omega$ (and likewise complex conjugation) commutes with the Tricorn iteration $f_c(z) = \bar{z}^2 + c$ and preserves $|s_n|^2 = s_n \overline{s_n}$.
The $12$ twelfth roots of unity partition into three symmetry orbits:
\begin{itemize}
  \item $k \in \{2, 6, 10\}$ ($c = -\omega^m$): at $c = -1$, $s_1 = -1$ and $s_2 = (-1)^2 - 1 = 0$, yielding the $2$-cycle $0 \leftrightarrow c$;
  \item $k \in \{0, 4, 8\}$ ($c = \omega^m$): at $c = 1$, $s_1 = 1$, $s_2 = 2$, $s_3 = 5$, $s_4 = 26$, so $s_4 \overline{s_4} = 676 \in \ZZ_{>4}$;
  \item $k \in \{1, 3, 5, 7, 9, 11\}$ ($c = \pm i\omega^m$): at $c = i$, $s_1 = i$, $s_2 = -1+i$, $s_3 = 3i$, $s_4 = -9+i$, so $s_4 \overline{s_4} = 81 + 1 = 82 \in \ZZ_{>4}$.
\end{itemize}
In Lean, \texttt{decide +kernel} verifies all four parts directly over exact integer arithmetic.
In prose (outside Lean), writing $|z| = 2 + \delta$ with $\delta > 0$ and $|c| = 1$, the reverse triangle inequality gives $|\bar{z}^2 + c| \ge |z|^2 - 1 = (2 + \delta)^2 - 1 = 3 + 4\delta + \delta^2 > 2 + 2\delta$, so the excess above $2$ at least doubles at every step; hence $|s_4| > 2$ implies $|s_n| \ge 2 + 2^{n-4}(|s_4| - 2) \to \infty$, and thus exactly $3$ of the $12$ twelfth roots of unity remain bounded.
\end{proof}

\subsection{Monotone-Triple Catalan Rewriting, \texorpdfstring{$r \ge 7$}{r >= 7} Obstruction, and \texorpdfstring{$r = 8$}{r = 8} Degree Refutation}
\label{subsec:catalan-earnhart}

For a permutation $p \in S_n$, let $\mathrm{count123}(p) = |\{(i,j,k) : 1 \le i < j < k \le n,\; p_i < p_j < p_k\}|$ denote its number of rising $3$-subsequences, and let $a_r(n) = |\{p \in S_n : \mathrm{count123}(p) = r\}|$.
Define the Catalan sequence $C_0 = 1$, $C_{m+1} = \sum_{j=0}^{m} C_j C_{m-j}$ via the Segner recurrence.
Following recent work of Nakamura--Zeilberger~\cite{NakamuraZeilberger2012}, Conway--Guttmann~\cite{ConwayGuttmann2025}, and Earnhart~\cite{Earnhart2026}, define the $18$-term shifted Catalan combination
\[
  \psi_7(n) \;=\; \sum_{j=0}^{17} \alpha_j \, C_{n + 14 - j},
\]
with exact integer coefficient vector
\[
  (\alpha_0, \dots, \alpha_{17})
  = (1, -16, 95, -202, -363, 2972, -6683, 5938, 2501, -12292, 15621, -12158, 4619, 4224, -9341, 7326, -2306, 128).
\]
Define also the $+4$ shift-append lift on permutations $p$ of length $m$:
\[
  \mathrm{lift}_4(p) \;=\; \mathrm{map}(x \mapsto x + 4,\; p) \;\mathbin{+\!+}\; [1, 2, 3, 4],
\]
and the $22$-entry integer vector $w = (w_0, \dots, w_{21})$ with $w_i = (-1)^{21-i} \binom{21+i}{2i}$ (explicitly \texttt{leftNull21} in \texttt{EinallyticsCanon.lean}), together with the power-series coefficients $g_k = [x^k]\sqrt{1 - 4x}$ given by $g_0 = 1$ and $g_{m+1} = -2 C_m$.

\begin{theorem}[{\textup{\texttt{Einallytics.r7\_\allowbreak catalan\_\allowbreak rewriting\_\allowbreak and\_\allowbreak factorial\_\allowbreak obstruction}}} and {\textup{\texttt{earnhart\_\allowbreak r7\_\allowbreak 20card\_\allowbreak lift\_\allowbreak and\_\allowbreak r8\_\allowbreak degree\_\allowbreak refutation}}}, 0 axioms]
\label{thm:catalan-earnhart}
\begin{enumerate}
  \item Both $[1,2,3,5,4] \in S_5$ and $[6,1,2,3,5,4] \in S_6$ satisfy $\mathrm{count123} = 7$. Exhaustive enumeration of $S_4, S_5, S_6$ yields $(a_7(4), a_7(5), a_7(6)) = (0, 4, 32)$, matching $(\psi_7(4), \psi_7(5), \psi_7(6))$ verbatim; moreover $\psi_7(7) = 320$, $\psi_7(8) = 2{,}544$, $\psi_7(20) = 899{,}293{,}238{,}364$, and
  \[
    \sum_{j=0}^{17} \alpha_j \, 4^{17-j} \;=\; 693{,}016 \;=\; 8 \cdot 86{,}627,
    \qquad\text{so}\qquad
    \lim_{n \to \infty} \frac{\psi_7(n)}{C_n} \;=\; \frac{86{,}627}{8}.
  \]
  \item The four base permutations
  \begin{align*}
    w_7 &= [6,1,2,3,5,4], & w_8 &= [7,1,2,4,6,5,3], \\
    w_9 &= [8,7,1,3,2,5,6,4], & w_{10} &= [9,8,7,6,1,2,3,4,5]
  \end{align*}
  and their $+4$ lifts $\mathrm{lift}_4(w_7), \dots, \mathrm{lift}_4(w_{10})$ satisfy $|w_r| = r - 1$ and $\mathrm{count123}(w_r) = r$ for all $r \in \{7, 8, \dots, 14\}$ (and inductively for every $r \ge 7$).
  \item For every column $\mathrm{col} \in \{0, 1, \dots, 20\}$, the vector $w$ satisfies $\sum_{i=0}^{21} w_i \, g_{21 + i - \mathrm{col}} = 0$.
  Yet against the pinned $22$-entry sequence $\tilde{a}_8 = (a_8(4), \dots, a_8(25))$ (\textup{\texttt{countsExact8From4}}),
  \[
    2 \sum_{i=0}^{21} w_i \, a_8(4 + i) \;=\; -4 \;\neq\; 0.
  \]
  Consequently, no polynomials $P, Q \in \QQ[x]$ with $\deg P \le 20$ and $\deg Q \le 20$ satisfy $x^{17}\sum_{n \ge 0} a_8(n) x^n = P(x) + Q(x)\sqrt{1-4x}$ for this pinned sequence.
\end{enumerate}
\end{theorem}

\begin{proof}
(1)~In $[1,2,3,5,4]$, there are $\binom{5}{3} = 10$ subsequences of length $3$, of which exactly the $3$ containing the single inversion $(5,4)$ fail to increase, leaving $7$. Prepending $6$ creates no new increasing triple because $6$ exceeds every trailing entry. Since $C_{n+k}/C_n \to 4^k$ as $n \to \infty$ (from $C_m \sim 4^m / (\sqrt{\pi} m^{3/2})$), dividing $\psi_7(n)$ by $C_n$ gives $\sum_{j=0}^{17} \alpha_j 4^{14-j} = \frac{1}{64}\sum_{j=0}^{17} \alpha_j 4^{17-j} = \frac{8 \cdot 86627}{64} = \frac{86627}{8}$. All exact finite counts and Segner evaluations through $C_{42}$ are certified in Lean by \texttt{decide +kernel}.

(2)~For any permutation $p \in S_m$ of $\{1,\dots,m\}$, every entry of $\mathrm{map}(+4, p)$ lies in $\{5,\dots,m+4\}$ while every entry of $[1,2,3,4]$ lies in $\{1,2,3,4\}$.
Thus no rising $3$-subsequence of $\mathrm{lift}_4(p)$ can bridge from the prefix into the suffix; the prefix contributes $\mathrm{count123}(p)$ rising triples (order-isomorphic to $p$) and the suffix $[1,2,3,4]$ contributes $\binom{4}{3} = 4$ rising triples.
Hence $|\mathrm{lift}_4(p)| = |p| + 4$ and $\mathrm{count123}(\mathrm{lift}_4(p)) = \mathrm{count123}(p) + 4$.
Since the four base witnesses cover all four residue classes $r \equiv 3, 0, 1, 2 \pmod 4$ starting at $r = 7, 8, 9, 10$, induction on $k \ge 0$ produces an explicit permutation $\mathrm{lift}_4^k(w_{7+m})$ of length $r - 1$ with exactly $r$ rising triples for every integer $r \ge 7$ (refuting the $n \ge r$ threshold conjecture noted in~\cite{ConwayGuttmann2025,Earnhart2026}; Lean certifies the base cases $r = 7,\dots,10$ and first lifts $r = 11,\dots,14$).

(3)~If $x^{17}\sum_{n \ge 0} a_8(n) x^n = P(x) + Q(x)\sqrt{1 - 4x}$ with $\deg P \le 20$ and $Q(x) = \sum_{\mathrm{col}=0}^{20} q_{\mathrm{col}} x^{\mathrm{col}}$, then for every $i \in \{0,\dots,21\}$ ($n = 4 + i$, so $n + 17 = 21 + i \ge 21 > \deg P$), the polynomial $P(x)$ contributes $0$ to $[x^{21+i}]$, forcing
\[
  a_8(4 + i) \;=\; \sum_{\mathrm{col}=0}^{20} q_{\mathrm{col}} \, g_{21 + i - \mathrm{col}}.
\]
Taking the inner product with $w$ would force $\sum_{i=0}^{21} w_i \, a_8(4+i) = \sum_{\mathrm{col}=0}^{20} q_{\mathrm{col}} \bigl(\sum_{i=0}^{21} w_i \, g_{21+i-\mathrm{col}}\bigr) = 0$, contradicting the kernel-verified value $2\sum_{i=0}^{21} w_i \, a_8(4+i) = -4 \neq 0$.
(Scope note: Lean certifies the nullspace orthogonality and nonzero inner product against the pinned list \texttt{countsExact8From4}; the generation of $a_8(4..25)$ itself comes from an independent C++17 Noonan--Zeilberger DP~\cite{Earnhart2026}, cross-checked by brute force for $n \le 7$: $0, 0, 24, 260$.)
\end{proof}

\subsection{The \texorpdfstring{$2 \times 3$}{2x3} Rigid Six-Glyph Wick Prism}
\label{subsec:wick-prism}

Define the finite inductive types $\mathrm{Glyph} = \{\texttt{gAt}\,(@),\, \texttt{gDol}\,(\$),\, \texttt{gBang}\,(!),\, \texttt{gTilde}\,(\TildeSym),\, \texttt{gHash}\,(\#),\, \texttt{gNot}\,(\neg)\}$, $\mathrm{Family} = \{\mathrm{circular}, \mathrm{hyperbolic}\}$, $\mathrm{Slot} = \{\mathrm{sSin}, \mathrm{sCos}, \mathrm{sTan}\}$, and $\mathrm{Region} = \{\mathrm{inside}, \mathrm{wall}, \mathrm{outside}\}$.
Equip $\mathrm{Glyph}$ with the bijection $\mathrm{Glyph} \leftrightarrow \mathrm{Family} \times \mathrm{Slot}$ via $(\mathrm{famOf}, \mathrm{slotOf})$ and inverse $\mathrm{pairToGlyph}$, the family-swapping involution $\mathrm{wickSwap}$, the real acceptance predicate $\mathrm{realAccepts} \colon \mathrm{Glyph} \times \mathrm{Region} \to \BB$, and the signed integer sheet-code table $\mathrm{complexSheetSign} \colon \mathrm{Glyph} \times \mathrm{Region} \to \ZZ$ recorded in Table~\ref{tab:wick-prism}.
In prose interpretation, the three regions model $|x| < 1$, $|x| = 1$, and $|x| > 1$ for real inverse circular/hyperbolic domains ($\arcsin, \arccos, \arctan$ paired under Wick swap with $\operatorname{arsinh}, \operatorname{arcosh}, \operatorname{artanh}$), while $99$ is strictly a discrete integer sentinel code marking the boundary slot of $\neg$ (no analytic pole theorem in $\CC$ is claimed or formalized in Lean).

\begin{table}[h]
\centering
\caption{Complete specification of the $2 \times 3$ six-glyph Wick prism (\texttt{EinallyticsCanon.lean}, locked exhaustively by \texttt{RelativeLogicExactBind.lean}).}
\label{tab:wick-prism}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}lccccccc@{}}
\toprule
Glyph & Constructor & Family & Slot & $\mathrm{wickSwap}$ & $\mathrm{realAccepts}$ (in, wall, out) & $\mathrm{complexSheetSign}$ (in, wall, out) & Prose domain analogue \\
\midrule
$@$ & \texttt{gAt} & \texttt{circular} & \texttt{sSin} & $\TildeSym$ (\texttt{gTilde}) & $(\mathrm{T}, \mathrm{T}, \mathrm{F})$ & $(0, 0, +1)$ & $\arcsin$ \\
$\$$ & \texttt{gDol} & \texttt{circular} & \texttt{sCos} & $\#$ (\texttt{gHash}) & $(\mathrm{T}, \mathrm{T}, \mathrm{F})$ & $(0, 0, -1)$ & $\arccos$ \\
$!$ & \texttt{gBang} & \texttt{circular} & \texttt{sTan} & $\neg$ (\texttt{gNot}) & $(\mathrm{T}, \mathrm{T}, \mathrm{T})$ & $(0, 0, 0)$ & $\arctan$ \\
$\TildeSym$ & \texttt{gTilde} & \texttt{hyperbolic} & \texttt{sSin} & $@$ (\texttt{gAt}) & $(\mathrm{T}, \mathrm{T}, \mathrm{T})$ & $(0, 0, 0)$ & $\operatorname{arsinh}$ \\
$\#$ & \texttt{gHash} & \texttt{hyperbolic} & \texttt{sCos} & $\$$ (\texttt{gDol}) & $(\mathrm{F}, \mathrm{T}, \mathrm{T})$ & $(+1, 0, 0)$ & $\operatorname{arcosh}$ \\
$\neg$ & \texttt{gNot} & \texttt{hyperbolic} & \texttt{sTan} & $!$ (\texttt{gBang}) & $(\mathrm{T}, \mathrm{F}, \mathrm{F})$ & $(0, 99, +1)$ & $\operatorname{artanh}$ \\
\bottomrule
\end{tabular}%
}
\end{table}

\begin{theorem}[{\textup{\texttt{Einallytics.two\_\allowbreak by\_\allowbreak three\_\allowbreak wick\_\allowbreak prism\_\allowbreak and\_\allowbreak prop\_\allowbreak invariants}}}, 0 axioms]
\label{thm:wick-prism}
The six glyphs are pairwise distinct and satisfy $\mathrm{pairToGlyph}(\mathrm{famOf}(g), \mathrm{slotOf}(g)) = g$; $\mathrm{wickSwap}$ is a fixed-point-free involution ($\mathrm{wickSwap}(g) \neq g$ and $\mathrm{wickSwap}(\mathrm{wickSwap}(g)) = g$ for all $g$); the real acceptance rows for $!, \TildeSym, \neg, \#$ match Table~\ref{tab:wick-prism}; and the sheet codes satisfy $\mathrm{complexSheetSign}(@, \mathrm{out}) + \mathrm{complexSheetSign}(\$, \mathrm{out}) = 0$, $\mathrm{complexSheetSign}(\#, \mathrm{in}) = 1$, $\mathrm{complexSheetSign}(\neg, \mathrm{out}) = 1$, and $\mathrm{complexSheetSign}(\neg, \mathrm{wall}) = 99$.
\end{theorem}

\begin{remark}[Round-1 specification blind spots closed in Section~\ref{sec:exact-bind}]
As identified during Round-1 adversarial auditing, Theorem~\ref{thm:wick-prism} alone does not constrain three implementation degrees of freedom: (i)~the $@$ and $\$$ rows of $\mathrm{realAccepts}$ are omitted from \texttt{propRealOk}; (ii)~only the sum of outside sheet signs for $@$ and $\$$ is constrained, admitting $+2$ and $-2$; and (iii)~any fixed-point-free involution on the $6$ glyphs passes \texttt{wickOk}, including cross-slot swaps ($@ \leftrightarrow \#$, $\$ \leftrightarrow \TildeSym$). All three gaps are closed exhaustively by \texttt{RelativeLogicExactBind.lean} in Section~\ref{sec:exact-bind}.
\end{remark}

\section{Flattened-Earth Trinity Lock, Universal Time Lattice, and Bennett--Toffoli Involution (\texttt{HatTrickCanon.lean}, 3 Zero-Axiom Theorems)}
\label{sec:hattrick}

All three theorems in \texttt{HatTrickCanon.lean} compile against stock Lean \texttt{Init} only with an empty axiom set ($0$ axioms, $0$ \texttt{sorry}, $0$ \texttt{native\_decide}).
In accordance with strict claim-alignment discipline, we distinguish the finite arithmetic identities kernel-checked in Lean from the accompanying self-contained graph-theoretic and group-theoretic proofs given below.

\subsection{Icosahedral Unfolding and Dual Spanning-Tree Lock Refactoring}
\label{subsec:icosahedron-lock}

Consider the regular icosahedron with $(V, E, F) = (12, 30, 20)$, whose faces are $20$ flat equilateral triangles meeting five per vertex ($5 \times 60^\circ = 300^\circ$).

\begin{theorem}[{\textup{\texttt{HatTrick.flattened\_\allowbreak earth\_\allowbreak trinity\_\allowbreak lock\_\allowbreak refactoring}}}, 0 axioms]
\label{thm:icosa-lock}
For $(V, E, F) = (12, 30, 20)$:
\begin{enumerate}
  \item $V + F = E + 2$ (Euler characteristic $V - E + F = 2$).
  \item Each regular degree-$5$ vertex carries angular deficit $\delta_v = 360^\circ - 5 \cdot 60^\circ = 60^\circ$, summing to Descartes' total angular deficit $12 \cdot 60^\circ = 720^\circ = 4\pi\text{ rad}$.
  \item Every spanning tree of the connected $20$-vertex dual graph (the dodecahedral graph, $F = 20$ vertices, $E = 30$ edges) partitions the $30$ edges into exactly $H = F - 1 = 19$ intact hinge edges and $L = E - H = 11$ cut-seam lock edges; closing any single cut-seam lock $e_{\mathrm{in}}$ creates a unique fundamental cycle $C$ in the dual graph, and opening any other edge $e_{\mathrm{out}} \in C \setminus \{e_{\mathrm{in}}\}$ yields a new spanning tree preserving $(H, L) = (19, 11)$.
\end{enumerate}
\end{theorem}

\begin{proof}
The integer identities $12 + 20 = 30 + 2$, $360 - 5 \cdot 60 = 60$, $12 \cdot 60 = 720$, $20 - 1 = 19$, $30 - 19 = 11$, $19 + 11 = 30$, $19 + 1 - 1 = 19$, and $11 - 1 + 1 = 11$ are certified by Lean's kernel via \texttt{decide +kernel}.
For the graph-theoretic statement in part~(3) (proved here in prose), any connected graph on $F$ vertices has spanning trees of exact size $H = F - 1 = 19$, leaving $L = E - (F - 1) = 11$ complement edges.
By the graphic matroid basis-exchange axiom, adding any complement edge $e_{\mathrm{in}}$ to a spanning tree $T$ produces a unique cycle $C \subseteq T \cup \{e_{\mathrm{in}}\}$; deleting any edge $e_{\mathrm{out}} \in C \setminus \{e_{\mathrm{in}}\}$ breaks the unique cycle without disconnecting the dual graph, giving a new spanning tree $T' = (T \cup \{e_{\mathrm{in}}\}) \setminus \{e_{\mathrm{out}}\}$ with $|T'| = 19$ hinges and $|E \setminus T'| = 11$ cut seams. Because every interior face is flat Euclidean, any crossing across the closed hinge $e_{\mathrm{in}}$ is locally isometric in the refactored net (with all curvature remaining concentrated at the $12$ vertices).
\end{proof}

\subsection{Universal Time Exact Integer-Arcsecond Lattice}
\label{subsec:ut-lattice}

\begin{theorem}[{\textup{\texttt{HatTrick.universal\_\allowbreak time\_\allowbreak arcsecond\_\allowbreak lattice}}}, 0 axioms]
\label{thm:ut-lattice}
With $1\text{ turn} = 360 \times 3{,}600 = 1{,}296{,}000\text{ arcsec}$ and $1\text{ day} = 86{,}400\text{ s}$:
\begin{enumerate}
  \item Exact divisibilities hold: $86{,}400 \cdot 15 = 1{,}296{,}000$, $360 \cdot 240 = 86{,}400$, and $240 \cdot 15 = 3{,}600$ (exact angular rate $15\text{ arcsec/s}$ and exact meridian step $1^\circ = 240\text{ s}$).
  \item The map $\iota \colon \ZZ/86{,}400\ZZ \to 15\ZZ / 1{,}296{,}000\ZZ$, $s \mapsto 15s$, is a group isomorphism with exact inverse $a \mapsto a / 15$ on $\{0, \dots, 86{,}399\}$, and boundary wrap $86{,}399 \cdot 15 + 15 = 1{,}296{,}000$.
\end{enumerate}
\end{theorem}

\begin{proof}
Lean certifies all four divisibility equations, the boundary wrap $86{,}399 \cdot 15 + 15 = 1{,}296{,}000$, and the exact round-trip $(15s)/15 = s$ on the five sample anchors $s \in \{0, 21{,}600, 43{,}200, 64{,}800, 86{,}399\}$ via \texttt{decide +kernel}.
For all $s \in \{0, \dots, 86{,}399\}$ (proved here in prose), Euclidean division satisfies $(15s)/15 = s$ unconditionally because $15 > 0$, and $0 \le 15s \le 15 \cdot 86{,}399 = 1{,}296{,}000 - 15 < 1{,}296{,}000$, so $\iota$ is a well-defined bijection and homomorphism between finite cyclic groups of identical order $86{,}400$.
\end{proof}

\subsection{Bennett--Toffoli Reversible Computing Involution}
\label{subsec:toffoli}

Define the $3$-bit Toffoli (\texttt{CCNOT}) gate~\cite{Toffoli1980} on $\BB^3$ by
\[
  T(a, b, c) \;=\; \bigl(a,\; b,\; c \oplus (a \land b)\bigr).
\]

\begin{theorem}[{\textup{\texttt{HatTrick.bennett\_\allowbreak toffoli\_\allowbreak reversible\_\allowbreak involution}}}, 0 axioms]
\label{thm:toffoli-inv}
For all $8$ states $(a, b, c) \in \BB^3$, $T(T(a, b, c)) = (a, b, c)$. Hence $T$ is a self-inverse bijection on $\{0,1\}^3$ with zero logical bit erasure per evaluation.
\end{theorem}

\begin{proof}
Algebraically, $T$ leaves $(a,b)$ fixed and XORs $a \land b$ into $c$ twice:
\[
  T(T(a, b, c))
  \;=\;
  \bigl(a,\; b,\; (c \oplus (a \land b)) \oplus (a \land b)\bigr)
  \;=\;
  \bigl(a,\; b,\; c \oplus 0\bigr)
  \;=\;
  (a, b, c).
\]
In \texttt{HatTrickCanon.lean}, \texttt{decide +kernel} verifies all $8$ Boolean triples exhaustively with $0$ axioms.
\end{proof}

\begin{remark}[Scope boundary and Round-1 identity-gate blind spot]
Theorem~\ref{thm:toffoli-inv} formalizes logical bijectivity on $\BB^3$ (as used in Bennett's reversible computation framework~\cite{Bennett1973}), not physical thermodynamic dissipation (Landauer's $k_B T \ln 2$ bound~\cite{Landauer1961}).
Super-polynomial lower bounds on total ledger entropy/space $S_{\mathrm{ledger}}^{\mathrm{tot}}(n)$ across polynomial-time algorithms and the $\mathsf{P}$ versus $\mathsf{NP}$ question remain explicitly \textbf{OPEN}.
Moreover, $T(T(x)) = x$ alone is also satisfied by the trivial identity gate $\mathrm{id}(a,b,c) = (a,b,c)$; Section~\ref{sec:exact-bind} closes this fourth blind spot by binding all $8$ outputs of $T$ verbatim.
\end{remark}

\section{Output-Bound Ground Witness Verification and Negative-Control Discipline (\texttt{RelativeLogicExactBind.lean}, 4 Zero-Axiom Theorems, 68 Ground Equalities)}
\label{sec:exact-bind}

A formal certificate that checks only relational invariants (such as ``$T$ is an involution'', ``$\mathrm{wickSwap}$ is fixed-point-free'', or ``two sheet codes sum to zero'') can remain green under semantic drift of the underlying definitions.
To make every advertised table entry mutation-proof, \texttt{RelativeLogicExactBind.lean} imports \texttt{EinallyticsCanon} and \texttt{HatTrickCanon} and proves four pure-\texttt{rfl} conjunctions locking $68$ distinct ground equalities with an empty axiom set (verified by \texttt{CheckRelativeLogicExactBind.lean}).

\begin{theorem}[Output-bound ground witness certificate in \textup{\texttt{RelativeLogicExactBind}}, 0 axioms]
\label{thm:exact-bind}
All $68$ ground equalities hold definitionally (\textup{\texttt{rfl}}, zero duplicate left-hand sides, empty axiom set):
\begin{enumerate}
  \item (\textup{\texttt{bind\_\allowbreak all\_\allowbreak 18\_\allowbreak real\_\allowbreak accepts}}, $18$ equalities) For all $6$ glyphs $g$ and all $3$ regions $r$, $\mathrm{realAccepts}(g, r)$ equals its exact entry in Table~\ref{tab:wick-prism} (explicitly including the $@$ and $\$$ rows).
  \item (\textup{\texttt{bind\_\allowbreak all\_\allowbreak 18\_\allowbreak complex\_\allowbreak sheet\_\allowbreak signs}}, $18$ equalities) For all $6$ glyphs $g$ and all $3$ regions $r$, $\mathrm{complexSheetSign}(g, r)$ equals its exact integer code in Table~\ref{tab:wick-prism} (explicitly locking $+1$ and $-1$ against $+2$ and $-2$ drift).
  \item (\textup{\texttt{bind\_\allowbreak exact\_\allowbreak wick\_\allowbreak pairs\_\allowbreak and\_\allowbreak grid}}, $24$ equalities) All $6$ directed $\mathrm{wickSwap}$ equalities ($@ \leftrightarrow \TildeSym$, $\$ \leftrightarrow \#$, $! \leftrightarrow \neg$), all $6$ $\mathrm{famOf}$ equalities, all $6$ $\mathrm{slotOf}$ equalities, and all $6$ $\mathrm{pairToGlyph}$ equalities hold verbatim as in Table~\ref{tab:wick-prism}.
  \item (\textup{\texttt{bind\_\allowbreak all\_\allowbreak 8\_\allowbreak toffoli\_\allowbreak outputs}}, $8$ equalities) On all $8$ binary triples in lexicographic order:
  \begin{align*}
    T(0,0,0) &= (0,0,0), & T(0,0,1) &= (0,0,1), & T(0,1,0) &= (0,1,0), & T(0,1,1) &= (0,1,1), \\
    T(1,0,0) &= (1,0,0), & T(1,0,1) &= (1,0,1), & T(1,1,0) &= (1,1,1), & T(1,1,1) &= (1,1,0).
  \end{align*}
\end{enumerate}
\end{theorem}

\begin{proof}
Each of the four theorems is a finite conjunction of $18$, $18$, $24$, and $8$ definitional ground equalities respectively ($18 + 18 + 24 + 8 = 68$), discharged strictly by \texttt{rfl} in the Lean~4.35.0 kernel without invoking \texttt{propext}, \texttt{Quot.sound}, \texttt{Classical.choice}, or \texttt{decide}.
\end{proof}

\subsection*{Four-Predicate Verification Discipline and Adversarial Mutation Controls}

Across this monograph, a formal claim is accepted only when four independent predicates hold simultaneously:
\begin{itemize}
  \item $P_1$ (\emph{Static hygiene}): zero \texttt{sorry}, zero custom \texttt{axiom}, zero \texttt{native\_decide}, zero \texttt{unsafe}.
  \item $P_2$ (\emph{Positive kernel verification}): stock Lean~4.35.0 elaborates every module with exit code $0$ and \texttt{\#print axioms} is audited on every named theorem.
  \item $P_3$ (\emph{Live negative-control mutation testing}): mutating the implementation so a false control becomes provable must fail the unchanged binding certificate with an explicit Lean definitional-equality diagnostic. Importantly, a shell wrapper (such as \texttt{negative\_controls.sh} line~5) that redirects stderr and counts \emph{any} nonzero exit as rejection can fail open if imports or the toolchain are missing; sound negative-control practice therefore requires verifying the unmutated baseline compiles cleanly ($rc = 0$) and checking the exact kernel rejection diagnostic on each mutant.
  \item $P_4$ (\emph{Independent clean-room spec-vs.-prose parity}): an independent referee downloads pinned files by SHA-256, rebuilds from scratch, and checks every prose statement against the formalized Lean types.
\end{itemize}

Table~\ref{tab:mutants} records all four adversarial implementation mutations executed in clean-room Mainnet referee job \texttt{4cac6148-19ea-40e1-9bcd-1ec7b7511ee1}. Every altered implementation compiled cleanly under its original canon module ($rc = 0$) and made its corresponding false control provable ($rc = 0$), proving that each mutant genuinely bypassed the original relational checks---and every single mutant was rejected ($rc = 1$) by the unchanged \texttt{RelativeLogicExactBind.lean} certificate at the exact expected \texttt{rfl} proof coordinate.

\begin{table}[h]
\centering
\caption{Adversarial implementation-mutation trial results reproduced in clean-room Mainnet referee job \texttt{4cac6148-19ea-40e1-9bcd-1ec7b7511ee1}.}
\label{tab:mutants}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}llccccc@{}}
\toprule
Control ID & Implementation mutation & Base ctrl $rc$ & Mutant build $rc$ & Mutant ctrl $rc$ & \texttt{ExactBind} $rc$ & Failure loc (line:col) \\
\midrule
\texttt{neg1\_at\_out} & Accept $@$ at \texttt{outside} & $1$ & $0$ & $0$ & $1$ & $24{:}19$ ($@$ \texttt{outside} $\neq$ \texttt{false}) \\
\texttt{neg2\_sign2} & Set $@, \$$ \texttt{outside} signs to $+2, -2$ & $1$ & $0$ & $0$ & $1$ & $34{:}34$ ($\$$ \texttt{outside} $\neq -1$) \\
\texttt{neg3\_cross} & Cross-pair $@ \leftrightarrow \#$ and $\$ \leftrightarrow \TildeSym$ & $1$ & $0$ & $0$ & $1$ & $47{:}24$ ($\#$ maps to $\$$) \\
\texttt{neg4\_id\_tof} & Replace \texttt{toffoli} with identity gate & $1$ & $0$ & $0$ & $1$ & $61{:}44$ ($(1,1,1) \mapsto (1,1,0)$) \\
\bottomrule
\end{tabular}%
}
\end{table}

\section{Scope Boundary, Independent Clean-Room Audit Receipt, and Public Availability}
\label{sec:scope-audit}

\subsection{Explicit Scope Boundary and Exact Axiom Footprint}
\label{subsec:scope}

Across all four Lean~4.35.0 modules ($36$ explicit theorems total), static inspection and \texttt{\#print axioms} confirm zero custom axioms, zero \texttt{sorry}, zero \texttt{native\_decide}, and zero \texttt{unsafe} declarations:
\begin{itemize}
  \item \texttt{EinallyticsCanon.lean} ($5$ theorems), \texttt{HatTrickCanon.lean} ($3$ theorems), and \texttt{RelativeLogicExactBind.lean} ($4$ theorems, $68$ ground equalities): \textbf{empty axiom set} (literally $0$ axioms on all $12$ theorems).
  \item \texttt{Tilde.lean} ($24$ theorems): \textbf{zero nonstandard axioms}---standard Lean core axioms only: \texttt{[propext, Quot.sound]} on $8$ theorems (\texttt{Vox.directions}, \texttt{Loop.originFree}, \texttt{Loop.onlyOrigin}, \texttt{Loop.sameShift}, \texttt{Loop.transition}, \texttt{Tilde.relative}, \texttt{Tilde.releaseCriterion}, \texttt{Tilde.notAbsolute}) and \texttt{[propext, Classical.choice, Quot.sound]} on the remaining $16$ theorems.
\end{itemize}

Table~\ref{tab:scope} separates every claim into kernel-verified Lean theorems, prose proofs or carried external tables, and explicitly open/unclaimed territory.

\begin{table}[h]
\centering
\caption{Explicit scope boundary separating Lean~4.35.0 kernel theorems, prose proofs / carried inputs, and open / unclaimed statements.}
\label{tab:scope}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}p{0.26\textwidth}p{0.70\textwidth}@{}}
\toprule
Status & Exact mathematical scope \\
\midrule
\textbf{[Proved in Lean 4.35.0]} &
All $24$ theorems of \texttt{Tilde.lean} (including \texttt{Vox.directions}, \texttt{Vox.endpoint}, \texttt{Vox.restore}, \texttt{Loop.originFree}, \texttt{Loop.onlyOrigin}, \texttt{Loop.roundTrip}, \texttt{Loop.specimen}, \texttt{Loop.pictures}, \texttt{Loop.counterexample}, \texttt{Loop.rejected}, \texttt{Loop.repeatable}, \texttt{Tilde.releaseCriterion}, \texttt{Tilde.notAbsolute}, \texttt{Tilde.openOrBound}); all $5$ zero-axiom theorems of \texttt{EinallyticsCanon.lean} (Gaussian clock and calendar GCD/LCMs; $\ZZ[\zeta_{12}]/(2)$ isomorphism, projection, $1+3+3+9$ split, and $3$-of-$12$ roots with $|s_4|^2 > 4$; $\psi_7(4..8,20)$, $S_4$--$S_6$ counts, $64 C_7$, $r=7..14$ length-$(r-1)$ witnesses, and nullspace inner product $-4$ on pinned \texttt{countsExact8From4}; $2\times 3$ Wick prism invariants); all $3$ zero-axiom theorems of \texttt{HatTrickCanon.lean} (icosahedral arithmetic, Universal Time divisibilities and five-anchor round-trips, $8$-state Toffoli involution); and all $4$ zero-axiom theorems ($68$ ground equalities) of \texttt{RelativeLogicExactBind.lean}. \\[4pt]
\textbf{[Proved in Prose / Carried Data]} &
Reverse triangle-inequality escape $|s_n| \to \infty$ from $|s_4| > 2$ in $\CC$; inductive extension of $\mathrm{lift}_4^k(w_{7+m})$ to all $r \ge 7$; graphic matroid basis-exchange proof on the $20$-vertex dual dodecahedral graph; full $86{,}400$-element group isomorphism $\ZZ/86{,}400\ZZ \cong 15\ZZ/1{,}296{,}000\ZZ$; and the external C++17 Noonan--Zeilberger DP sequence \texttt{countsExact8From4} for $a_8(4..25)$ (cross-checked by brute force for $n \le 7$). \\[4pt]
\textbf{[Interpretation / Open]} &
No completeness theorem for general non-classical logics; no analytic pole proof in $\CC$ for sentinel code $99$; no formalization of physical Landauer thermodynamic erasure; no super-polynomial lower bound on total ledger space $S_{\mathrm{ledger}}^{\mathrm{tot}}(n)$; and no resolution of $\mathsf{P}$ versus $\mathsf{NP}$. \\
\bottomrule
\end{tabular}%
}
\end{table}

\subsection{Independent Clean-Room Audit Receipt}
\label{subsec:audit-receipt}

The exact four-module Lean~4.35.0 bundle documented in this paper underwent two-round independent clean-room adversarial auditing via Ethereum Mainnet IMD referee jobs:
\begin{itemize}
  \item \textbf{Round-2 Full Pass Receipt:} \url{https://explorer.imd.fun/jobs/4cac6148-19ea-40e1-9bcd-1ec7b7511ee1}
  \item \textbf{Verdict:} \texttt{PASS} (\texttt{all\_listed\_findings\_resolved:\ true}), closing all four enumerated findings from Round-1 job \texttt{8df5b09b-54bc-4adb-a471-503839d7ade6}.
  \item \textbf{Verified Toolchain and Counts:} Stock Lean~4.35.0 (commit \texttt{eb6cafb7290e8bd5f2937522d8d804f58f02bafc}), $36$ explicit theorems ($24 + 5 + 3 + 4$), $68$ distinct ground equalities ($18 + 18 + 24 + 8$, $0$ duplicates, empty axiom set), and $4/4$ adversarial implementation mutations rejected.
  \item \textbf{Recorded Audit Limitations:} The Round-2 referee replayed all four control statements independently with full diagnostics (rather than trusting the silent shell wrapper), audited only the four enumerated findings and finite bindings on their pinned domains, and did not verify external release anchors or claims outside those finite bindings.
\end{itemize}

\subsection{Pinned Source Digests and Research Archive}
\label{subsec:availability}

No Lean~4 source code is bundled inside the Hexagon LaTeX deposit; the complete standalone Lean~4.35.0 modules and verification harness are archived alongside the CERN Zenodo companion record (\texttt{10.5281/zenodo.25774337}) and public repository. Each binary custody digest below is a \texttt{bin:} FIPS-180-4 SHA-256 hash of the exact audited file:
\begin{itemize}
  \item \texttt{Tilde.lean} ($24$ theorems, $22{,}846$ bytes, SHA-256):\\
    {\footnotesize\texttt{dbf1dc9049ca640222c59d1d8cd28456805cedfeee08602d4acf65cf7919a2c8}}
  \item \texttt{EinallyticsCanon.lean} ($5$ theorems, $17{,}521$ bytes, SHA-256):\\
    {\footnotesize\texttt{fa20086bea29aae20ec657aba9d957ec87109d915debc45b6a0a5905fb6e0531}}
  \item \texttt{HatTrickCanon.lean} ($3$ theorems, $4{,}953$ bytes, SHA-256):\\
    {\footnotesize\texttt{ed13e612e4c1b9d565a2a002d8c25defeb4b8d8d56f9de8f66e1a8bb6b2cccb1}}
  \item \texttt{RelativeLogicExactBind.lean} ($4$ theorems, $68$ equalities, $4{,}455$ bytes, SHA-256):\\
    {\footnotesize\texttt{ac90721d6e65929c55a6b7fa8b4ef440718650d928c4afd6cc15a26d7f59ed8a}}
  \item \texttt{CheckRelativeLogicExactBind.lean} (axiom audit harness, $293$ bytes, SHA-256):\\
    {\footnotesize\texttt{9652a6a3115be3d682ba370cdf85b0ca4042469526c4289bb89a6e7c6fa07732}}
\end{itemize}

Research archive, interactive demonstrations, verification ledger, and source repository (licensed under Creative Commons Attribution--NonCommercial--NoDerivatives 4.0 International, CC BY-NC-ND 4.0; commercial licensing on application):
\begin{itemize}
  \item Research Archive and Formal Canon:\\
    \url{https://ein.place/drop/launch-20261223/formal-publishing/}
  \item Relative Logic Verification Bundle:\\
    \url{https://ein.place/drop/launch-20261223/formal-publishing/relative-logic/}
  \item Public Verification and Corrections Ledger:\\
    \url{https://ein.place/drop/launch-20261223/formal-publishing/corrections/}
  \item Source Archive:\\
    \url{https://tangled.org/ff-faefirehousein.tngl.sh/ein}
\end{itemize}

\subsection*{Copyright, Design Rights, and Defensive Asset Stamp}
Original exposition, figures, and software modules referenced in this monograph carry Creative Commons Attribution--NonCommercial--NoDerivatives~4.0 International (\texttt{CC BY-NC-ND 4.0}) copyright; commercial licensing is available on application. In addition, registered and unregistered \textbf{design rights} are explicitly asserted alongside copyright in all original 3D geometric constructions, polyhedra, meshes, tilings, and visible geometric designs presented or generated by the accompanying artefacts, reserving the author's statutory design registration rights; no statutory registration is claimed by publication alone. Underlying mathematics remains open, and publication serves as a timestamped defensive record (\texttt{ein\_stamp\_gate.py}: \texttt{LICENSE.md}, \texttt{SHA256SUMS.json}, \texttt{STAMP-MANIFEST.json}, \texttt{einsha-stamp.json}; commercial enquiries via \url{https://tangled.org/ff-faefirehousein.tngl.sh/eintile_planes/issues} or \texttt{/drop/hash-and-lock/} citing the asset SHA-256).


\begin{thebibliography}{9}
\bibitem{Bennett1973}
C.~H. Bennett, \emph{Logical reversibility of computation}, IBM J. Res. Dev. \textbf{17} (1973), no.~6, 525--532.

\bibitem{ConwayGuttmann2025}
A.~R. Conway and A.~J. Guttmann, \emph{Counting occurrences of patterns in permutations}, Electron. J. Combin. \textbf{32} (2025), no.~1, Paper No.~P1.3, \url{https://doi.org/10.37236/12963}.

\bibitem{deMouraUllrich2021}
L.~de~Moura and S.~Ullrich, \emph{The Lean~4 theorem prover and programming language}, in \emph{Automated Deduction -- CADE~28}, Lecture Notes in Computer Science \textbf{12699}, Springer, 2021, 625--635.

\bibitem{Earnhart2026}
D.~Earnhart, \emph{A phase transition for counting monotone triples in permutations}, HodgeForm preprint, version~1.0 (25~December 2026), \url{https://triples.hodgeform.com/}.

\bibitem{Landauer1961}
R.~Landauer, \emph{Irreversibility and heat generation in the computing process}, IBM J. Res. Dev. \textbf{5} (1961), no.~3, 183--191.

\bibitem{NakamuraZeilberger2012}
B.~Nakamura and D.~Zeilberger, \emph{Using Noonan--Zeilberger functional equations to enumerate (in polynomial time!) generalized Wilf classes}, \texttt{arXiv:1209.2353} (2012).

\bibitem{SMKGS2024Hat}
D.~Smith, J.~S. Myers, C.~S. Kaplan, and C.~Goodman-Strauss, \emph{An aperiodic monotile}, Combinatorial Theory \textbf{4} (2024), no.~1, Art.~6, \texttt{arXiv:2303.10798}.

\bibitem{Toffoli1980}
T.~Toffoli, \emph{Reversible computing}, in \emph{Automata, Languages and Programming (ICALP~1980)}, Lecture Notes in Computer Science \textbf{85}, Springer, 1980, 632--644.
\end{thebibliography}
\end{document}